\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.96in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Information across two boundaries in a Gaussian spin glass},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, mutual information, spin overlap, log-concavity, minimum cut}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\KL}{KL}

\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Information across two boundaries\\in a Gaussian spin glass}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25123490}\end{center}
\begin{abstract}
How much does the spin pattern on one boundary reveal about the pattern on another, if we ignore the overall sign on each? We bound the disorder average of this mutual information on any finite graph with independent standard Gaussian couplings and no external field. Draw two independent equilibrium samples at the same disorder and color the vertices according to whether the samples agree. Let $b$ be the probability that deleting at most $k$ edges destroys all paths between the sets in at least one of the two colors. Our upper bound is a temperature-dependent constant times $k+b^{-1}-1$. The probability averages over both samples and the couplings. The proof combines a switch of two replicas with sharp moment bounds for a ratio of log-concave functions. On the free square, assuming a bound on prediction of bond products from a surrounding rim, positive site order forces cuts of logarithmic size to be rare for a positive fraction of separated rim pairs.
\end{abstract}

\section{Spin patterns and cuts}

A sample from an Ising model gives a pattern on any set of vertices. We retain all pairwise spin products within the set, so that the pattern is known up to an overall reversal. We compare two such observations. They come from a \emph{single} sample, whereas the geometry used to bound their dependence comes from \emph{two} samples.

Let $G=(V,E)$ be a finite simple graph. For $0<\beta<\infty$ and independent standard Gaussian $J_e$, take
\[
 \mu_J(\sigma)=Z(J)^{-1}\exp\Big(\beta\sum_{e\in E} J_e X_e(\sigma)\Big),
 \qquad X_{ij}(\sigma)=\sigma_i\sigma_j,\qquad \sigma\in\{-1,1\}^V.
\]
We use $\av{\cdot}$ for expectation at fixed $J$ and $\E$ for the remaining randomness. All logarithms are natural. For disjoint nonempty sets $A,B$ let $T_A,T_B$ be the two patterns just described. At fixed $J$ let $P$ be their joint law and $Q$ the product of its marginals. Write $\ell=dP/dQ$ and $I_J(A,B)=\KL(P\Vert Q)$.

Draw $\sigma,\tau$ independently from $\mu_J$ and color vertex $i$ by $\rho_i=\sigma_i\tau_i$. For each sign use the graph induced by the vertices of that color. Let $D$ be the smaller of the two minimum edge cut sizes between $A$ and $B$ in these graphs. In particular $D=0$ if one color has no path from $A$ to $B$. Paths can use the whole graph. For integers $k\ge0$ put
\[
 b=b_{AB}(k)=\E\av{\mathbf1_{\{D\le k\}}}.
\]
The constant-color configurations ensure $b>0$. Set $\lambda=4\beta$ and, for a standard normal $g$, put
\[
 H_\beta=\frac{\E e^{(1+\lambda)|g|}}{\E e^{-\lambda |g|}}.
\]

\begin{theorem}\label{th:entropy}
For every such graph, pair of sets and $k$,
\begin{equation}\label{eq:entropy}
 \E I_J(A,B)\le 2(1+\lambda)(b^{-1}-1)+\lambda k\log H_\beta .
\end{equation}
Also, for $t=b/(4+5\lambda)$,
\begin{equation}\label{eq:tail}
 \E\, E_P \ell^t\le 2 H_\beta^{\lambda kt}.
\end{equation}
\end{theorem}

In \eqref{eq:tail}, $E_P$ samples the pattern pair jointly at fixed disorder. Thus the bound controls the upper tail of the information density $\log\ell$.

For instance, a probability bounded below that one color has no path gives bounded mean information, regardless of the sizes of the sets. More generally, if $k$ grows, conditioning on the first sample could make cutting the second sample much more difficult than the averaged probability suggests. Our main analytic step controls this effect. We bound inverse moments of conditional probabilities using the log-concavity of two densities, one obtained by restricting a partition sum.

On the two-dimensional Edwards--Anderson square take as sets two square rims of side $3r$ separated by a distance comparable to $r$. Suppose the mean of the largest variance explained by a rim in predicting a unit linear combination of core bond products is $O(r)$. If the mean squared site overlap stays bounded away from zero along a volume sequence, then for some $c,C>0$ a positive fraction of the nearby rim pairs specified in Section~\ref{sec:square} must satisfy $b\le C/\log r$ at $k=\lfloor c\log r\rfloor$. This occurs at every sufficiently large selected width along arbitrarily large volumes of the sequence. Theorem~\ref{th:square} gives the precise normalization and limits. We do not establish the prediction bound or settle the low-temperature phase.

\paragraph{Related work.}
Chayes, Machta and Redner \cite{CMR} developed a two-replica cluster representation. We use its blue bonds in the spin-glass form of Machta, Newman and Stein \cite[Sec.~II]{MNS}. Gandolfi \cite[Theorem 3.1, Remark 2 and Sec.~4.4]{Gandolfi} switches active components of a folded pair to compare joint and product probabilities, including the disagreement sector of a spin glass. We choose which of the two colors to switch from the graph and retain the joint mass of each pattern pair on the switching event. The resulting likelihood bound leads to \eqref{eq:entropy} even when the probability of simultaneous connections is large.

Earlier work on the square uses prediction from one rim \cite{Rim} and contacts between opposite colors at neighboring sites that reach a rim \cite{Contacts}. Here we estimate the information between separated rims from the size of a cut in the overlap field. The square argument uses the separating cuts of \cite{Rim} and estimates the covariance between different scales directly from this information. We include the proof.

\section{A sharp comparison for log-concave functions}

Let $p$ be a positive log-concave probability density on $\R^n$, and $q\ge p$ a finite-valued log-concave function. We allow $q$ to have infinite integral. Write $f=p/q$ and take expectations under $p$.

\begin{theorem}\label{th:ratio}
The number $d=\E\log(1/f)$ is finite. Put $m=1+d$. Then
\begin{equation}\label{eq:ratio}
 \E f^u\le\frac{1+u}{1+mu}\quad(u>0),\qquad
 \E f^{-s}\le\frac{1-s}{1-ms}\quad(0<s<1/m).
\end{equation}
For each $d\ge0$ a single pair attains equality throughout these ranges. In particular, for $b=\E f$,
\begin{equation}\label{eq:inverse}
 d\le 2(b^{-1}-1),\qquad \E f^{-b/4}\le2.
\end{equation}
\end{theorem}

The argument uses three known facts. The exponential smoothing below, for integrable $q$, is the reflected complement of the privacy profile identity in Gopi, Lee and Wutschitz \cite[Theorem 3.3, (5)]{GLW}, after normalizing $q$ and shifting the threshold. Pr\'ekopa's marginal theorem \cite[Theorem 6]{Prekopa} gives log-concavity. The last step is the comparison with an exponential random variable of the same mean for distributions whose mean residual life never exceeds the original mean \cite[Theorem 3.A.55]{SS}. We give the short calculation for our moments.

\begin{proof}
Take a standard exponential random variable $U$ independent of $D_0=\log(1/f)$, and write $Z_0=D_0+U$. Its survival function is
\[
 S(x)=\Pr(Z_0>x)=\int_{\R^n}\min\{p(y),e^{-x}q(y)\}\,dy .
\]
Indeed the conditional probability at $y$ is $\min\{1,e^{-x}/f(y)\}$. The logarithm of the integrand is the minimum of two concave functions of $(x,y)$ and hence concave. Apply the marginal theorem, restricting $x$ to any bounded interval first. Thus $S$ is log-concave, $S(0)=1$ and $S$ tends to zero by dominated convergence. Concavity of $\log S$ gives an exponential upper bound at infinity, so $\E Z_0=m<\infty$.

For $x,y\ge0$, considering $x$ and $y$ on the segment from $0$ to $x+y$ gives $S(x+y)\le S(x)S(y)$. Hence
\[
 T(x)=\E(Z_0-x)_+=\int_x^\infty S(v)\,dv\le mS(x),\qquad
 T(x)\le m e^{-x/m},
\]
where the second inequality uses $T'=-S$. For any real $v<1/m$, Taylor's formula with integral remainder and Tonelli's theorem give
\[
 \E e^{vZ_0}=1+vm+v^2\int_0^\infty e^{vx}T(x)\,dx
 \le \frac{1}{1-mv}.
\]
Divide by $\E e^{vU}=1/(1-v)$ to obtain \eqref{eq:ratio}. Taking $u=1$ yields $m\le2/b-1$, so $s=b/4$ gives \eqref{eq:inverse}.

For $d>0$ take $a,c>0$ with $a/c=d$, set $h=ac/(a+c)$ and let
\[
 q(x)=he^{ax},\qquad p(x)=h\min\{e^{ax},e^{-cx}\}
 \quad(x\in\R).
\]
Here $D_0=(a+c)x_+$ has mass $1/m$ at zero and, conditional on being positive, an exponential distribution of mean $m$. Adding $U$ gives the exponential distribution of mean $m$, as follows by multiplying Laplace transforms. This proves simultaneous sharpness, including the threshold for finite inverse moments. For $d=0$ take $q=p$.
\end{proof}

\section{Switching and the cost of a cut}

\subsection{A comparison at fixed disorder}

On every edge satisfied by both samples, independently place a blue bond with probability $1-\exp(-4\beta|J_e|)$. Satisfaction means $J_eX_e>0$. All other edges are closed. Each blue component has constant color $\rho$. Write $\mathcal E$ for the event that at least one color has no blue component meeting both $A$ and $B$, and put
\[
 s_J(\sigma)=\Pr(\mathcal E\mid J,\sigma).
\]
This probability includes the second sample and the bond choices. It is positive since all bonds can close. The following comparison is valid also for deterministic finite real couplings.

\begin{lemma}\label{lem:switch}
For every pattern pair $z$, writing $T=(T_A,T_B)$,
\[
 P(z)\Pr(\mathcal E\mid J,T(\sigma)=z)\le Q(z).
\]
Consequently, for $t>0$,
\begin{equation}\label{eq:switch}
 I_J(A,B)\le\av{-\log s_J(\sigma)},\qquad
 E_P\ell^t\le\av{s_J(\sigma)^{-t}} .
\end{equation}
\end{lemma}

\begin{proof}
Use $(\sigma,\rho)$ as coordinates for the samples. An opposite-color edge has weight one. On equal-color edges expand
\[
 e^{2\beta J_e X_e(\sigma)}
 = e^{-2\beta|J_e|}\big(1+(e^{4\beta|J_e|}-1)
                \mathbf1_{\{J_e X_e(\sigma)>0\}}\big).
\]
The second term selects a blue bond with the stated conditional probability. Keeping the colors and bonds fixed, simultaneous flips of both samples on any collection of blue components preserve the joint weight. This includes isolated sites.

On $\mathcal E$ choose a nonconnecting color $c$ by a fixed tie rule and flip every component of that color meeting $B$. Elsewhere use the identity. The choice depends only on the colors and the blue graph, so the map is an involution. On $\mathcal E$ it leaves $\sigma$ unchanged on $A$ and replaces it on $B$ by $-c\tau$, since the sites of color $-c$ there already have that value. Thus the left side of the lemma is exactly the probability at fixed $J$ of $\mathcal E$ together with $(T_A(\sigma),T_B(\tau))=z$. Dropping $\mathcal E$ gives $Q(z)$. It follows that
\[
 \ell(z)\,\E[s_J(\sigma)\mid J,T(\sigma)=z]\le1 .
\]
Apply conditional Jensen with $-\log x$ and $x^{-t}$.
\end{proof}

\subsection{From an averaged cut probability to a conditional one}

Gauge the first sample to all plus, putting $K_e=J_eX_e(\sigma)$. Conditional on $K$ the color field $\rho$ has law $\mu_K$. The density of $K$ satisfies
\begin{equation}\label{eq:gauge}
 p(K)\ \propto\ \exp\Big(-|K|^2/2+\beta\sum_e K_e\Big)/Z(K).
\end{equation}
Indeed at fixed first sample the substitution preserves the Gaussian weight and partition function, and the transformed joint density is independent of that sample. The reciprocal partition function also occurs in the correlated disorder of Nishimori \cite[Sec.~II A]{Nish}. For log-concavity after conditioning on a spin sample in a mean-field setting see Boursier and Mourrat \cite[Sec.~5]{BM}.

Let $\mathcal A=\{D\le k\}$ and $f(K)=\mu_K(\mathcal A)$. With $Z_{\mathcal A}$ the partition sum restricted to $\mathcal A$, we have $f=Z_{\mathcal A}/Z$. Both $p$ and $p/f$ are log-concave by convexity of the logarithms of the two partition sums. In particular \eqref{eq:inverse} applies with the $b$ of Theorem~\ref{th:entropy}.

For every $\rho$ in $\mathcal A$ choose a cut $S_\rho$ of size at most $k$ in one color, using a fixed rule depending only on $\rho$. Put $L_\rho(K)=\sum_{e\in S_\rho}|K_e|$ there, and put $L_\rho=0$ otherwise. We need the auxiliary variable
\[
 B_0(K)=E_{\mu_K}\big[\mathbf1_{\mathcal A}e^{L_\rho(K)}\big].
\]
The conditional density of $K$ given $\rho$ is proportional to
\[
 \exp\Big(-|K|^2/2+\beta\sum_{ij\in E}K_{ij}(1+\rho_i\rho_j)\Big)/Z(K)^2 .
\]
Given all the other coordinates, the logarithm of the weight relative to a standard normal has derivative bounded in absolute value by $4\beta$. Comparison with its value at zero gives
$\E[e^{|K_e|}\mid \rho,K_{E\setminus\{e\}}]\le H_\beta$.
The selected edges are fixed given $\rho$. Iterating this bound on those edges gives
\begin{equation}\label{eq:B}
 \E_p B_0\le b H_\beta^k .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:entropy}]
On $\mathcal A$ closing the selected edges suffices for $\mathcal E$. Given $K,\rho$ this costs probability at least $e^{-\lambda L_\rho(K)}$. Jensen's inequality for $x^{-\lambda}$ conditional on $\mathcal A$ gives
\[
 s_J(\sigma)\ge f(K)\left(B_0(K)/f(K)\right)^{-\lambda}.
\]
Take negative logarithms and average. By \eqref{eq:switch}, \eqref{eq:inverse}, Jensen's inequality for $\log B_0$ and \eqref{eq:B},
\[
 \E I_J(A,B)\le (1+\lambda)\E_p[-\log f]+\lambda\log\E_p B_0
 \le 2(1+\lambda)(b^{-1}-1)+\lambda k\log H_\beta .
\]
For $t=b/(4+5\lambda)$ we have $\lambda t<1$ and $s=(1+\lambda)t/(1-\lambda t)\le b/4$. H\"older's inequality gives
\[
 \E\av{s_J(\sigma)^{-t}}
 \le(\E_p B_0)^{\lambda t}\big(\E_p f^{-s}\big)^{1-\lambda t}
 \le 2 H_\beta^{\lambda kt}.
\]
The second part of \eqref{eq:switch} finishes the proof.
\end{proof}

\section{A necessary geometry for order on the square}\label{sec:square}

Take the nearest-neighbor square $\Lambda_L=\{1,\ldots,L\}^2$ with free boundary, at the same fixed $\beta$ and with the same Gaussian law. Write $N=L^2$ and
\[
 P_L=\E\av{\left(N^{-1}\sum_{i\in\Lambda_L}\sigma_i\tau_i\right)^2}
     =N^{-2}\sum_{a,b\in\Lambda_L}\E\av{\sigma_a\sigma_b}^2 .
\]
All distances below are in the maximum norm. At each dyadic width $r\ge2$, tile from the lower left by squares $A$ of side $r$ in lattice sites. Retain tiles whose enlargement $Q_A$ by $r$ sites on each side lies in $\Lambda_L$. Let $U_A$ be the outermost layer of $Q_A$. Orient edges to the right and up, and let $I_A$ consist of edges with tail in $A$. Define
\[
 v_A=\mu_J(X_{I_A}\mid\sigma_{U_A})-\mu_J X_{I_A},\qquad
 W_A=\av{v_Av_A^{\mathsf T}},\qquad
 a_{r,L}=\frac{r^2}{N}\sum_A\E\frac{\|W_A\|_{\rm op}}{r}.
\]
Thus $\|W_A\|_{\rm op}$ is the largest variance explained by the rim among linear combinations of core bond products with unit coefficient norm. The vector $v_A$ depends only on the pattern $T_{U_A}$ by spin reversal symmetry.

Let $\mathcal P_{r,L}$ consist of ordered pairs $A,B$ of retained tiles with $\operatorname{dist}(Q_A,Q_B)\ge3r$ and minimum distance between the cores at most $40r$. Each tile has at most a constant number of partners. Use $b_{U_A U_B}(k)$ of Section 1, with paths in the entire square. We take volume limits along any fixed unbounded set $\mathcal L$ of sizes, with $r$ held fixed.

\begin{theorem}\label{th:square}
Suppose there is an unbounded set $\mathcal R$ of dyadic widths with
\begin{equation}\label{eq:operator}
 \sup_{r\in\mathcal R}\limsup_{L\in\mathcal L,\ L\to\infty}a_{r,L}<\infty .
\end{equation}
If $\liminf_{L\in\mathcal L,\ L\to\infty}P_L>0$, there are $c,C,\eta>0$ such that for every sufficiently large $r\in\mathcal R$,
\begin{equation}\label{eq:necessary}
 \limsup_{L\in\mathcal L,\ L\to\infty}
 \frac{r^2}{N}\sum_{(A,B)\in\mathcal P_{r,L}}
 \mathbf1\left\{b_{U_AU_B}(\lfloor c\log r\rfloor)\le\frac C{\log r}\right\}
 \ge\eta .
\end{equation}
\end{theorem}

In particular, assume \eqref{eq:operator} for all volumes. If for every $c,C>0$ the width liminf along $\mathcal R$ of the left side of \eqref{eq:necessary} is zero, then $P_L\to0$. Otherwise one could restrict to an ordered subsequence, where the volume limsup can only decrease. Thus the two criteria concern a linear prediction problem on one rim and a path problem between two rims.

We give the proof in two steps. For brevity write $\limsup_L$ for the volume limit superior along $\mathcal L$. Set
\[
 K_{AB}=\av{v_Av_B^{\mathsf T}},\qquad
 h_{r,L}=\frac{r^2}{N}\sum_{(A,B)\in\mathcal P_{r,L}}
        \E\frac{\|K_{AB}\|_{\rm F}}{r^{3/2}},
\]
where F denotes Frobenius norm.

\subsection{Pairs of annuli}

\begin{lemma}\label{lem:annuli}
Under \eqref{eq:operator}, if $\liminf_{r\in\mathcal R,\ r\to\infty}\limsup_L h_{r,L}=0$, then $P_L\to0$ along $\mathcal L$.
\end{lemma}

\begin{proof}
Take finitely many widths $r_1,\ldots,r_n$ in $\mathcal R$, each at least four times the preceding one. Write $R_i=16r_i$. Let brackets denote expectation over disorder and the uniform ordered site pair $a,b$. Keep pairs with $a$ at least $4R_n$ from the boundary and $\|a-b\|_\infty>4R_n$. Set all auxiliary variables to zero on discarded pairs, which have proportion $O(R_n/L)$ for large $L$.

For a kept pair write $F=\sigma_a\sigma_b$ and $u_e=\Cov_{\mu_J}(F,X_e)$. For a positive integer $l$ let $S_l$ be the cut from distance $l-1$ to $l$ about $a$. On each $S_l$ with $R_i\le l<2R_i$ put
\[
 z_{i,S_l}=\frac{u_{S_l}}{R_i\|u_{S_l}\|_2}
\]
with zero at a vanishing denominator. Put $z_i=0$ elsewhere. Its squared norm is at most $1/R_i$. Let $Y_i=\sum_A z_{i,I_A}^{\mathsf T}v_A$ at width $r_i$.

The square buffers meeting this sum miss both $a$ and $b$. By nearest-neighbor conditional independence, the covariance of $F$ with each centered bond is unchanged when we replace that bond by its rim prediction. Thus
\[
 \av{FY_i}=\frac1{R_i}\sum_{R_i\le l<2R_i}\|u_{S_l}\|_2.
\]
Negating the couplings on $S_l$ negates $\av F$ by flipping all spins inside. Rotate those couplings $J$ to $-J$ along $J\cos\theta+J'\sin\theta$, $0\le\theta\le\pi$, with an independent standard normal vector $J'$ on the cut. The velocity is standard normal independent of the current disorder, and the gradient of $\av F$ there is $\beta u_{S_l}$. Integrating the absolute derivative and dividing by two gives $\E|\av F|\le\beta\sqrt{\pi/2}\,\E\|u_{S_l}\|_2$. Averaging yields
\begin{equation}\label{eq:pair}
 P_L\le O(R_n/L)+\beta\sqrt{\pi/2}\,[\av{FY_i}] .
\end{equation}

Each sum for $Y_i$ uses at most a constant number of tiles. A tile occurs for at most $O(r_i^2)$ centers. Thus the coefficient norm bound and Cauchy--Schwarz give
\begin{equation}\label{eq:variance}
 [\av{Y_i^2}]\le C a_{r_i,L}.
\end{equation}
Here and below absolute constants in estimates may change from line to line.

For $i<j$ put $r=r_j$. The inner cut tails lie at distance at most $2R_i$ from $a$. Their own buffers and their buffers at width $r$ lie within distance $2R_i+2r\le10r$. All outer buffers lie at distance at least $R_j-1-2r=14r-1$. The two buffers are separated by at least $4r-1\ge3r$. Consequently inside $\av{Y_iY_j}$ one can replace each inner prediction by its centered bond and then by the prediction from the rim at width $r$. Both replacements use conditional independence with the outer variable. The inner and outer tiles so obtained form pairs in $\mathcal P_{r,L}$ since $2R_i+2R_j\le40r$.

Let $D_i(a)$ be the union of the cuts defining $z_i$. At fixed $a,b,J$ a pair $A,B$ contributes in absolute value at most
\[
 (R_iR_j)^{-1/2}
 \big\|K_{AB}[I_A\cap D_i(a),I_B]\big\|_{\rm F}.
\]
For fixed $A,B$ there are $O(r^2)$ possible centers, and any one row occurs for only $O(R_i^2)$ centers. Thus the sum of these restricted norms over centers is at most $C r R_i\|K_{AB}\|_{\rm F}$ by Cauchy--Schwarz. Averaging over the pair of sites and the disorder gives
\begin{equation}\label{eq:cross}
 [|\av{Y_iY_j}|]\le C\sqrt{r_i}\, h_{r_j,L}.
\end{equation}
Choose the widths successively so that $\sqrt{r_{j-1}}\limsup_L h_{r_j,L}\le2^{-j}$ for $j\ge2$. Average \eqref{eq:pair} over $i$ and apply Cauchy--Schwarz to $F$ and $n^{-1}\sum_iY_i$. By \eqref{eq:operator}, \eqref{eq:variance} and \eqref{eq:cross} the limiting upper bound on the second moment of the latter is $O(1/n)$. Send $n$ to infinity.
\end{proof}

\subsection{Information required by a large covariance}

\begin{proof}[Proof of Theorem~\ref{th:square}]
The lemma gives $\limsup_L h_{r,L}\ge h_0>0$ at all sufficiently large selected widths. For a pair $A,B$ at fixed disorder write
\[
 x=v_A,\qquad y=v_B,\qquad K=K_{AB},\qquad
 w=\frac{\max(\|W_A\|_{\rm op},\|W_B\|_{\rm op})}{r},\qquad
 \alpha=\frac{\|K\|_{\rm F}^2}{r^3}.
\]
Cauchy--Schwarz gives $\|K\|_{\rm op}\le wr$ and $KK^{\mathsf T}\preceq\|W_B\|_{\rm op}W_A$. As $\tr W_A\le2r^2$, we have $\alpha\le2w$. The integral of $w$ with respect to disorder and the pair weights $r^2/N$ has bounded volume limsup uniformly in the selected widths by \eqref{eq:operator}. The integral of $\sqrt\alpha$ on $w>M$ therefore costs at most $O(M^{-1/2})$ in this limit. On $\alpha<\delta$ the cost is $O(\sqrt\delta)$ since the weights have bounded sum. Fix $M$ large and $\delta>0$ small. On the remaining event
\[
 \mathcal G=\{w\le M,\ \alpha\ge\delta\}
\]
we have $\sqrt\alpha\le\sqrt{2M}$. It follows that for some $\gamma>0$ and every sufficiently large selected width,
\[
 \limsup_L\frac{r^2}{N}\sum_{(A,B)\in\mathcal P_{r,L}}\Pr_J(\mathcal G)\ge\gamma .
\]

Consider the joint and product laws $P,Q$ of the two rim patterns at fixed $J$ in $\mathcal G$. The function $Z_1=|x^{\mathsf T}Ky|/r^3$ depends only on those patterns. Since $\|x\|,\|y\|\le 2\sqrt2\,r$, we have $Z_1\le8M$ and $E_P Z_1\ge\alpha$. Under the product law
\[
 E_Q Z_1^2=r^{-6}\tr(K^{\mathsf T}W_A K W_B)
 \le M^2\alpha/r\le2M^3/r.
\]
Thus $\{Z_1\ge\delta/2\}$ has $P$-probability at least $\delta/(16M)$ and $Q$-probability at most $8M^3/(r\delta^2)$. Applying the log-sum inequality to this event and its complement gives, for sufficiently large $r$,
\[
 I_J(U_A,U_B)\ge c_1\log r
\]
on $\mathcal G$, for some $c_1>0$. Indeed an event of probabilities $p_0,q_0$ gives the lower bound $p_0\log(1/q_0)-\log 2$.

Since the pair weights have bounded sum, for some $\xi>0$ the pairs with $\Pr_J(\mathcal G)\ge\xi$ have total weight at least $\gamma/2$ in the volume limsup. Each such pair satisfies $\E I_J(U_A,U_B)\ge\xi c_1\log r$. Choose $c>0$ with $\lambda c\log H_\beta\le\xi c_1/2$. Theorem~\ref{th:entropy} with $k=\lfloor c\log r\rfloor$ gives \eqref{eq:necessary} with $C=4(1+\lambda)/(\xi c_1)$ and $\eta=\gamma/2$.
\end{proof}


\begin{thebibliography}{10}

\bibitem{BM}
J. Boursier and J.-C. Mourrat.
Free energy of non-convex multi-species Ising spin glasses with external fields.
\arxiv{2610.18350v1} (2026).

\bibitem{CMR}
L. Chayes, J. Machta and O. Redner.
Graphical representations for Ising systems in external fields.
\emph{J. Stat. Phys.} \textbf{93}, 17--32 (1998).
\DOI{10.1023/B:JOSS.0000026726.43558.80}.

\bibitem{Gandolfi}
A. Gandolfi.
Random-cluster correlation inequalities for Gibbs fields.
\emph{J. Stat. Phys.} \textbf{173}, 249--267 (2018).
\DOI{10.1007/s10955-018-2130-x}. Numbering from \arxiv{1804.04247}.

\bibitem{GLW}
S. Gopi, Y. T. Lee and L. Wutschitz.
Numerical composition of differential privacy.
\emph{Advances in Neural Information Processing Systems} \textbf{34} (2021).
\arxiv{2106.02848v3}.

\bibitem{MNS}
J. Machta, C. M. Newman and D. L. Stein.
The percolation signature of the spin glass transition.
\emph{J. Stat. Phys.} \textbf{130}, 113--128 (2008).
\DOI{10.1007/s10955-007-9446-2}.

\bibitem{Nish}
H. Nishimori.
Anomalous distribution of magnetization in an Ising spin glass with correlated disorder.
\emph{Phys. Rev. E} \textbf{110}, 064108 (2024).
\DOI{10.1103/PhysRevE.110.064108}.

\bibitem{Rim}
Y. R. Pei.
Bond point-to-set correlations and spin-glass order in two dimensions.
Zenodo, version 1 (2026). \DOI{10.5281/zenodo.25114959}.

\bibitem{Contacts}
Y. R. Pei.
Signed and unsigned contacts between blue clusters in the two-dimensional Edwards--Anderson model.
Zenodo, version 2 (2026). \DOI{10.5281/zenodo.25117659}.

\bibitem{Prekopa}
A. Pr\'ekopa.
\href{https://rutcor.rutgers.edu/Prekopa/pdf/SCIENT2.pdf}{On logarithmic concave measures and functions}.
\emph{Acta Sci. Math. (Szeged)} \textbf{34}, 335--343 (1973).

\bibitem{SS}
M. Shaked and J. G. Shanthikumar.
\emph{Stochastic Orders}. Springer, 2007.
\DOI{10.1007/978-0-387-34675-5}.

\end{thebibliography}
\end{document}